\documentclass[11pt]{amsart}
\usepackage{lmodern,amsmath,amssymb,amsthm,enumitem,tikz,microtype}
\definecolor{darkblue}{rgb}{0,0,.7}
\definecolor{darkred}{rgb}{.68,0,0}
\definecolor{darkgreen}{rgb}{0,.28,0}
\definecolor{darkmagenta}{rgb}{.36,0,.36}
\usepackage[colorlinks=true,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue]{hyperref}
\def\ts{\hskip.03cm}
\newcommand{\defn}[1]{\emph{\color{darkblue}#1}}
\newcommand{\defna}[1]{\emph{\color{darkred}#1}}
\newcommand{\defng}[1]{\emph{\color{darkgreen}#1}}

\newcommand{\sref}[1]{\S\ts\ref{#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\clU}{\overline U}
\newcommand{\Cut}{\mathcal K}
\newcommand{\Tree}{\mathcal T}
\setlist[enumerate]{label=\textnormal{(\roman*)},ref=\roman*,nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\title[Continuous blooming of convex polytopes]{Continuous blooming of convex polytopes}
\author[Igor Pak]{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA, Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}
\date{December 25, 2026}
\begin{document}

\begin{abstract}
We construct a simplicial convex $3$-polytope with a simple edge net
which cannot be reached by continuously increasing the dihedral angles.
Even with arbitrary reversals, some angle must leave the interval
between its initial value and~$\pi$. For every simplicial convex
$3$-polytope and every spanning tree of cuts, we give a simultaneous
motion of the hinges separating all cuts for a short time. Finally,
we prove that every source unfolding of a convex polytope in arbitrary
dimension admits a monotone blooming. This proves the bounded case
of a conjecture of Miller and Pak.
\end{abstract}
\maketitle
\vskip-1.5cm

\section{Introduction}

Cut a convex polyhedron along a spanning tree of its edges and lay
the surface flat. Suppose the pieces fit together without overlap.
Can we carry out this operation continuously in space, keeping the
faces rigid and opening the dihedral angles one at a time or all at once?

There are two difficulties. A cut edge has two copies
which coincide at the start, and we would like all copies of each vertex
to separate simultaneously. Later in the motion, faces far apart on the
cut surface can get in each other's way. We show that for simplicial
polyhedra the first problem always has a solution if we allow either
sign of the initial angular velocities. For the second problem we construct nets
in which every successful motion must take an initially nearly flat
hinge a fixed distance away from flat.

\smallskip
\subsection{Edge unfoldings}\label{model}
Let $P\subset\RR^3$ be a convex $3$-polytope. Cutting $\partial P$
along a spanning tree of its edges, called the \defn{cut tree}, gives
a closed disk~$K$. Its uncut edges are the \defn{hinges}. The
\defn{hinge tree} $T$ has the facets of $P$ as vertices and the uncut
edges as links. This is the dual tree complementary to the cut tree. Write $E(T)$ for
the set of hinges.
Fix one facet and place successive neighbors flat across
their common hinges, following~$T$. This gives the \defn{planar development}
of~$K$. We call this an \defn{edge net}
if distinct points can have the same image only when both belong to
$\partial K$. A net is \defng{simple} if the development is one-to-one
on all of~$K$.

A \defna{blooming} of this net is a continuous motion from the original
surface to its planar development, with each facet rigid and each hinge
intact. At every time, if two distinct points of $K$ coincide,
both must lie on $\partial K$. Write
$\alpha_e$ for the interior dihedral angle at a hinge~$e$, and
$\theta_e(t)$ for its angle at time~$t$, with the same choice of side.
Thus, for $0\le t\le1$,
\[
  0<\theta_e(t)<2\pi,\qquad
  \theta_e(0)=\alpha_e,\qquad \theta_e(1)=\pi .
\]
At $0$ or $2\pi$ the two incident facets would overlap.
We allow passage through~$\pi$. A blooming is \defn{monotone} if every
$\theta_e$ is nondecreasing. In particular, a hinge may remain stationary
for any length of time.

\smallskip
\begin{theorem}\label{negative}
There is a simplicial convex $3$-polytope with integer vertices and a
simple edge net which admits no blooming satisfying
\begin{equation}\label{box}
                 \alpha_e\le\theta_e(t)\le\pi
                  \qquad\text{for all $e$ and all $t$.}
\end{equation}
In particular, this net admits no monotone blooming.
\end{theorem}
\smallskip

The angles in~\eqref{box} may reverse direction arbitrarily often.
In fact we can exempt eight hinges from~\eqref{box} and enlarge all
the other intervals by a fixed amount. The following is our main result.

\smallskip
\begin{theorem}\label{main}
There is a sequence of simplicial convex $3$-polytopes with integer
vertices, a bounded number of facets and simple edge nets, each with a
set $J$ of eight hinges, such that
\[
         \max_{e\in J}\alpha_e\longrightarrow0,\qquad
         \max_{e\notin J}(\pi-\alpha_e)\longrightarrow0.
\]
There is an $\varepsilon>0$ such that every blooming of every sufficiently
late member of the sequence satisfies
\begin{equation}\label{escape}
          \max_{0\le t\le1,\ e\notin J}|\theta_e(t)-\pi|>\varepsilon .
\end{equation}
\end{theorem}
\smallskip

Indeed, under~\eqref{box} the maximum in~\eqref{escape} tends to zero,
proving Theorem~\ref{negative}. We do not know whether these nets
admit unrestricted bloomings. We return to this question in
\sref{final}.

\smallskip
\subsection{Starting the motion}
The next result applies to \emph{every} cut tree, even when the
planar development overlaps. Once we fix a root facet, the angles
determine every other facet recursively along~$T$.

\smallskip
\begin{theorem}\label{local}
For every simplicial convex $3$-polytope and every edge cut tree there
is a nonempty open set of rate vectors $a=(a_e)_{e\in E(T)}$ such that
\[
                     \theta_e(t)=\alpha_e+t\,a_e
\]
gives an embedding of the whole cut disk for all sufficiently small
$t>0$. All the rates can be chosen nonzero.
\end{theorem}
\smallskip

The rates may have either sign. Whether they can all be positive
is a separate question.

\smallskip
\subsection{Source unfoldings}
Let $P\subset\RR^d$ be a convex $d$-polytope, $d\ge3$, and let $s$
lie in the relative interior of a facet. Give $S=\partial P$ its
intrinsic metric, in which distance is the infimum of lengths of paths
in~$S$. The \defn{cut locus} $\Cut$ of $s$ is the closure of the set of
points joined to $s$ by more than one shortest path. Cutting along
$\Cut$ and developing into the hyperplane of the source facet gives
the \defn{source unfolding}. Its closed flat region $\clU$ is tiled by
convex pieces of facets called \defn{source cells}, described in
\sref{cells}. The cuts may run through facets. The uncut parts of the ridges
(faces of dimension $d-2$) serve as hinges. A blooming now moves
the folded surface continuously to the flat region, keeping the cells
rigid and the hinges intact. Only boundary points may coincide.
Each dihedral angle, measured in a two-plane perpendicular to the
hinge, increases weakly to~$\pi$ in a monotone blooming.

\smallskip
\begin{theorem}\label{source}
Every source unfolding of a convex $d$-polytope, $d\ge3$, with source
in a facet interior, admits a monotone blooming. If there are $N$ source
cells, the motion takes $N-1$ steps, opening one hinge at a time.
Throughout the motion the interior of the unfolding is mapped
isometrically for intrinsic length metrics and stays disjoint from
the image of its boundary.
\end{theorem}
\smallskip

We prove Theorems~\ref{local} and~\ref{source} in
\sref{start} and~\sref{higher}, respectively.
The proof of Theorem~\ref{main} occupies
\S\S\ts\ref{geom}--\ref{real}. The first two proofs are independent
of the construction.

\bigskip
\section{Background}

\subsection{Choosing the cuts}
Do the nets illustrated by D\"urer in 1525 have analogues for all
convex polyhedra? More precisely, Shephard~\cite{She75} asked whether
every convex $3$-polytope has an edge net. Ghomi~\cite{Gho14} proved that
every such polytope has a simple
edge net after a suitable affine transformation. Barish~\cite{Bar26}
recently disproved \defna{D\"urer's conjecture}. In one construction
a simplicial polytope has a simple net, but every sufficiently strong
vertical compression of the polytope has no edge net at all.
Our construction also uses thin polytopes. We arrange that a particular
tree still gives a simple net after compression and study the motion
to that net.

The distinction between a planar layout and a continuous folding was
already apparent for nonconvex polyhedra. Biedl, Lubiw and Sun
\cite[Thm.~4]{BLS05} constructed an orthogonal polyhedron with a net
that cannot be folded to it. Their obstruction uses a locked chain in
space. In the plane the \defng{carpenter's rule theorem} of Connelly, Demaine
and Rote~\cite{CDR03} straightens every simple open polygonal
chain while making all pairwise distances nondecreasing. In
particular, the absolute turning angles are nonincreasing. For a polyhedral
surface, asking only for monotone
dihedral angles already leads to Theorem~\ref{negative}.

\smallskip
\subsection{Moving a prescribed net}
When the hinge tree is a path, Demaine, Demaine, Hart, Iacono,
Langerman and O'Rourke~\cite{DDH+11} gave a blooming by successive
rotations. They also showed how to refine an arbitrary
unfolding of a convex polyhedron to obtain a blooming, using a linear
number of additional cuts. The refinement allows different parts of
the same original facet to move relative to one another.
Eppstein~\cite{Epp25} extended the path construction to caterpillars,
i.e., trees which become paths upon deletion of their leaves.
He distinguished the question whether every net blooms from the
question whether every bloomable net blooms monotonically.
Theorem~\ref{negative} rules out an affirmative answer to both
questions together. To resolve the second question negatively by this
example one would still need to produce an unrestricted blooming.

Aloupis et al.~\cite{ADL+08} proved that a nested polyhedral band
can be cut along one edge and unfolded continuously. Here the band
is the part of a convex polyhedral surface between two parallel
planes with no vertex between them. It is nested if one section
projects orthogonally inside the other.
More recently, Demaine and O'Rourke~\cite{DO26} constructed an edge
unfolding of every convex prismatoid, the convex hull of two possibly
degenerate polygons in parallel planes. Their blooming opens one
hinge at a time, monotonically. Their choice of cuts works for all positive
heights with the two bases fixed in projection. When both bases are
nondegenerate, their tree
of \emph{cuts} is a caterpillar. Eppstein's sufficient condition
concerns the complementary tree of \emph{hinges}.

\smallskip
\subsection{Unfolding along the cut locus}
The source unfolding goes back to the shortest path construction of
Sharir and Schorr~\cite{SS86}. Miller and Pak~\cite{MP08} developed
the theory of source images and cut loci in arbitrary dimension.
Motivated by a question of Connelly, they conjectured that every
convex polyhedron admits a continuous blooming
\cite[Def.~9.11 and Conj.~9.12]{MP08}, and suggested the source
unfolding as a candidate. One difficulty with opening the supporting
halfspaces successively is that the pieces carried by a moving
hyperplane can become disconnected, see Pak and Pinchasi
\cite[Ex.~5.3]{PP11}.

In dimension three, Demaine et al.~\cite[Thm.~2]{DDH+11} proved that
the source unfolding blooms, using a depth-first traversal and a
comparison of shortest paths on successively enlarged polyhedra.
When the cut locus lies in the edge graph this gives a blooming
of an edge net,
see O'Rourke and V\^{i}lcu~\cite{OV24}. We use the same traversal and
comparison in all dimensions. An elementary rotation identity gives
the needed distance estimate. We also verify agreement at intersections
of closed cells and separation at endpoints of shortest paths on the
cut boundary. Theorem~\ref{source} thus proves the bounded case of
\cite[Conj.~9.12]{MP08} with the proposed choice of unfolding.

\bigskip
\section{Separating the cuts}\label{start}

\begin{proof}[Proof of Theorem~\ref{local}]
We first assign velocities to separate the copies of each vertex.
We then make the edge length derivatives vanish by adding a common
velocity to all copies of each vertex.

\smallskip
\noindent\emph{Separating the vertices.}
At a vertex $v$ write $r_i=w_i-v$ for the vectors along the incident
cut edges, indexed cyclically. Between $r_i$ and $r_{i+1}$ the
incident triangles form a fan corresponding to one copy of~$v$.
Let $C_i$ be the union of their tangent sectors translated to the
origin. If there is only one cut edge at $v$, we give the unique
copy temporary velocity zero.

Otherwise, intersect the tangent cone at $v$ with a transverse plane
to obtain a convex polygon. Every incident edge gives a vertex of
this polygon. Choose the cyclic order so that $r_h\times r_j$ has
nonnegative scalar product with the rays from $h$ to $j$ in this order.
The sign is reversed on the complementary arc. Assign temporary
velocities $b_i$ to the copies of $v$ by the equations
\[
                 b_i-b_{i-1}=r_i\times\sum_j r_j .
\]
These are consistent since the right sides sum to zero. For $i\ne k$,
let $A$ be the cyclic interval $k+1,\ldots,i$. Cancelling the terms
with both indices in $A$ gives
\[
            b_i-b_k=\sum_{h\in A,\ j\notin A}r_h\times r_j .
\]
The arc from $h$ to $j$ contains the $i$th fan, and the
complementary arc contains the $k$th. Thus each summand has
nonnegative scalar product with $C_i$ and nonpositive scalar
product with $C_k$. No summand vanishes identically on both fans, since
a line through two vertices of the section polygon cannot contain
two distinct sides. Thus $b=b_i-b_k\ne0$, and
\begin{equation}\label{sector}
     \langle b,(b_i+x)-(b_k+y)\rangle\ge\|b\|^2
                 \qquad(x\in C_i,\ y\in C_k).
\end{equation}

\smallskip
\noindent\emph{Preserving lengths.}
Add the same unknown $u_v\in\RR^3$ to the velocities of all copies
of~$v$. Require the first derivative of each squared edge length
to vanish. At either end of a cut edge the jump of temporary
velocities is perpendicular to the edge. Its two copies therefore
give the same equation. We obtain one inhomogeneous equation per
original edge, with the rigidity matrix of $P$ as coefficient matrix.
By Dehn's infinitesimal rigidity theorem~\cite{Deh16,IS10} its rank
is $3|V|-6$, where $V$ is the vertex set of~$P$. Euler's formula and
simpliciality give exactly
$3|V|-6$ edges, one per row. Thus we can solve for the $u_v$.

The three velocities on each triangle are induced by an infinitesimal
rigid motion. Across an uncut edge the difference of the two motions
vanishes on its line, so it is an infinitesimal rotation about that
line. Take the resulting signed angular rates $a_e$ and use them as
constant rates along the hinge tree. The initial velocities agree
with the ones just constructed up to a common infinitesimal rigid
motion, which we may remove by moving the root.

\smallskip
\noindent\emph{Separating the triangles.}
It suffices to check pairs of triangles meeting in the original
polytope. Uncut neighbors continue to meet just in their hinge.
If two triangles meet only at $v$, their tangent sectors have no
common ray. Thus for vectors $x,y$ in these two sectors,
\[
                 \|x-y\|\ge c\,(\|x\|+\|y\|)
\]
for some $c>0$, by compactness after normalization. For the same
copy of $v$ this angular separation persists. For different copies,
a coincidence of the images of $v+x$ and $v+y$ at times $t\downarrow0$
would imply $x,y=O(t)$, since both triangles move by $O(t)$.
Divide by $t$ and take a subsequential limit. The common correction
$u_v$ cancels, contradicting~\eqref{sector}.

Finally let $F,G$ meet along a cut edge. Call an endpoint
\defn{split} if it has distinct copies in $F$ and $G$. Write $s_F,s_G$ for the
unit vectors in the two triangles perpendicular to the edge and
pointing inwards. Put $n=s_F-s_G$. At a split endpoint the velocity
of the $F$-copy relative to the $G$-copy has positive scalar product
with~$n$. Indeed each nonzero summand in the jump across this ray
is perpendicular to the edge and weakly separates $s_F,s_G$.
These vectors span the perpendicular plane, so at least one of the
two inequalities is strict for each such summand.

Project $n$ orthogonally onto the plane perpendicular to the moving
$G$-edge. Use this projection as normal to a separating plane through
that edge. The opposite vertices of $F,G$ lie strictly on the desired
sides at time zero. At split endpoints the strict derivative just
proved puts the $F$-copy on the desired side for small positive time.
At least one endpoint is split since the cut tree has more than
one edge. The triangles can therefore meet only at an unsplit
endpoint, which is a single point of~$K$.

All the strict inequalities used for separation persist under a
small perturbation of the rates, since the fixed normals in~\eqref{sector} still give
positive gaps between the translated sectors. There are only finitely many
pairs of triangles.
The resulting open set contains a vector off all coordinate hyperplanes.
\end{proof}

\bigskip
\section{Blooming the source unfolding}\label{higher}

\subsection{The tree of cells}\label{cells}
We use the following properties of the source unfolding from
\cite[Thm.~2.9, Prop.~2.10, Cor.~2.11, Thm.~3.5 and Def.~9.1]{MP08}.
Identify the flat development with a subset $\clU$ of the source
hyperplane and denote its interior by~$U$. The continuous folding map
$E:\clU\to S$ is isometric on each cell. It takes $U$ bijectively onto
$S\setminus\Cut$ and takes
$\partial U$ into~$\Cut$. All faces of dimension at most $d-3$
lie in~$\Cut$. The closed pieces obtained in each facet by cutting
along $\Cut$ develop to finitely many convex $(d-1)$-dimensional
\defn{source cells}. Equivalently, in a facet these are the full-dimensional
regions obtained by assigning each point to its nearest source image.
The images are found by developing shortest paths to that facet
into its supporting hyperplane.

The uncut adjacencies of the cells form a tree $\Tree$ rooted at
the cell containing~$s$. The \defn{attachment} of a child to its
parent is the closure of the uncut portion of the ridge joining
the two cells. Its affine hull is the axis of rotation.
By a radial segment we mean a straight segment in $\clU$ starting at $s$.
The radial segment to an interior point of a cell folds to
a shortest path, traversing the cells on the tree path to that cell
in order.

\smallskip
\begin{lemma}\label{radial}
For $x\in\clU$, $x\ne s$, we have $[s,x)\subset U$.
Let $C_x$ be the last cell traversed for positive length by $[s,x]$.
Every cell containing $x$ descends from $C_x$, possibly equaling it,
and every attachment on the intervening tree path contains~$x$.
\end{lemma}
\smallskip

\begin{proof}
Approach $x$ by interior points of any incident cell $C$. The radial
segments fold to shortest paths and so does their limit, since the
lengths converge to the distance from $s$ to $E(x)$. The path up to but
excluding its endpoint avoids $\Cut$, by
\cite[Prop.~1.2 and Cors.~2.2, 2.11]{MP08}. This proves the first
assertion. In particular every ridge crossing before the endpoint
is ordinary and transverse. A path arriving from a facet interior
cannot start running along a ridge, since the two facets unfold
locally into a single Euclidean space.

The crossings in the approximating paths occur in the fixed order
of the ancestors of $C$. Pass to a subsequence on which their
parameters converge. Two consecutive crossings can coalesce only at
$x$, since otherwise the folded path would meet a face of dimension
at most $d-3$ before its endpoint. The last positive-length cell is
therefore determined by the open segment just before $x$, independently
of~$C$. All subsequent crossings tend to $x$, and the attachments
are closed.
\end{proof}

Thus rigid maps of the cells agreeing across attachments agree on
all their intersections. This gives a continuous map on the entire
closed unfolding for every placement obtained by hinge rotations.

\smallskip
\subsection{A shortest path comparison}
We give the dimension-independent form of the comparison
in~\cite[Lemmas~4--5]{DDH+11}. The supporting hyperplane of a facet
is its affine hull. Its inward halfspace is the closed halfspace
containing the polytope.

\smallskip
\begin{lemma}\label{path}
Let a shortest path on $S$ traverse facets $F_1,\ldots,F_k$, $k\ge2$,
in this order, for positive lengths and with transverse crossings
in ridge interiors. Its first endpoint $x$ may lie on the boundary of $F_1$ and its
last endpoint $y$ lies in the relative interior of $F_k$. Open
the hinges in order from $x$ towards $y$, at each step rotating
the already straightened prefix. Then $x$ stays strictly inside the
inward halfspace of $F_k$ until the last hinge is flat.
\end{lemma}
\smallskip

\begin{proof}
Write $H_i$ for the supporting hyperplane of $F_i$ and $H_i^+$
for its inward halfspace. Initially $x$ lies strictly inside $H_j^+$
for $j\ge2$. Otherwise the chord from $x$ to an interior point of
the $j$th segment lies on $F_j$ and shortens the path, which has
a genuine turn at the first crossing.

Replace $P$ by $K_0=\bigcap_{i=1}^k H_i^+$. The path remains shortest
on $\partial K_0$. Indeed, nearest-point projection onto $P$ is
$1$-Lipschitz, fixes the endpoints and takes $\partial K_0$ into
$\partial P$. This argument allows $K_0$ to be unbounded.

Put the origin on $A=H_1\cap H_2$. If $u_1,u_2$ are the inward
unit normals and $\psi$ is their angle, opening the first hinge
through $\beta\in[0,\psi]$ gives the inward normal
\[
 u_\beta'=\frac{\sin(\psi-\beta)}{\sin\psi}\,u_1
                 +\frac{\sin\beta}{\sin\psi}\,u_2 .
\]
Write $K_\beta$ for the intersection with the first inequality
replaced by $\langle u_\beta',z\rangle\ge0$. The coefficients are
nonnegative, so
\[
 K_0\subset K_\beta,\qquad K_\beta\cap H_1^+=K_0,\qquad
             \partial K_\beta\cap H_1^+\subset\partial K_0 .
\]
Let $e\in H_1$ be the unit vector perpendicular to $A$ pointing into
$H_2^+$. Write $x=v+ae$ and $z=w+be$ for any $z\in H_1\cap H_2^+$,
where $v,w\in A$, $a>0$ and $b\ge0$. The rotating endpoint is
$x_\beta=v+a(\cos\beta\,e-\sin\beta\,u_1)$. Thus
\begin{equation}\label{hinge}
        \|x_\beta-z\|^2-\|x-z\|^2=2ab(1-\cos\beta)\ge0 .
\end{equation}

As long as $x_\beta\in K_\beta$, the rotating first segment lies
on $\partial K_\beta$ by convexity, and the fixed suffix stays on
the boundary as well. The path remains shortest. Indeed, for
$\beta>0$, a competing path on $\partial K_\beta$ from $x_\beta$
to $y$ must cross $H_1$, since $x_\beta$ lies outside $H_1^+$
and $y$ lies inside. After its last crossing $z$ it lies on
$\partial K_0$. Replace its prefix by the chord $[x,z]$ in
$\partial K_0$. By~\eqref{hinge} this does not increase length.
The original path on $\partial K_0$ was shortest and its length
has been preserved by the rotation.

Finally, $\langle u_2,x_\beta\rangle=a\sin(\psi-\beta)>0$ until
the hinge is flat. If $x_\beta$ first reaches any $H_j$ with
$j\ge3$, the path is still shortest at that instant. A chord in
$K_\beta\cap H_j$ to an interior point of its $j$th segment shortens
it, since there is still a turn at the first crossing or, when
$\beta=\psi$, at the second. This contradiction permits the full
rotation. The first two segments now form a straight segment in $H_2$
by local shortestness across the ridge. The moving inequality has
become redundant. We are in the same situation with one fewer
halfspace and the asserted strict inequalities for the new endpoint.
Induction completes the proof.
\end{proof}

\smallskip
\subsection{The motion}
\begin{proof}[Proof of Theorem~\ref{source}]
Fix the root and process the children of each cell recursively in
any fixed order, finishing one subtree before starting the next.
Here a subtree consists of a cell and all its descendants. Once all children
of a nonroot cell $C$ have been
processed, its whole subtree is flat in the original supporting
hyperplane of $C$. Rotate this subtree into its parent $A$ about
their attachment, leaving everything else fixed. Open each hinge
monotonically to $\pi$ in its own time interval. Lemma~\ref{radial} gives
a continuous family $\Phi_t:\clU\to\RR^d$ from $E$ to the flat inclusion.

In the flat development the subtree of $C$ lies across the attachment
hyperplane from $s$ and meets that hyperplane exactly in the attachment.
Indeed radial segments to interior points cross the attachment.
For a limiting point on its hyperplane, the crossings converge to
that point since $s$ lies strictly on the other side. This property
is unchanged if we place the development in the plane of $A$.
The entire original facet of $A$ lies on the parent side of the
ridge. Hence the flattened subtree avoids that facet except at the
attachment.

During the rotation the moving hyperplane supports $P$ by the
normal formula in Lemma~\ref{path}. At intermediate angles it meets
$P$ only along the original ridge, and the moving subtree meets the
affine hull of this ridge only at the attachment. At the start the
cell $C$ is still in place and its processed children meet $P$ only
at their attachments. At the end the same holds for $C$ itself.
It follows by induction over the steps that
\begin{equation}\label{original}
                 \Phi_t(z)\in P\quad\Longrightarrow\quad
                 \Phi_t(z)=E(z).
\end{equation}
This excludes unwanted contacts on~$P$.

At time zero $E$ has the required separation. During a step two
stationary points cannot acquire a new coincidence. The moving
subtree is a rigid copy of part of the flat development. It remains
to compare a moving point with a stationary one outside~$P$.
Every stationary point outside $P$ belongs to a completed branch in
the original supporting hyperplane of an ancestor $B$ of $C$, by
depth-first order. For a point $x$ of the moving subtree off the attachment, the
last cell $C_x$ of Lemma~\ref{radial} belongs to the moving subtree.
Otherwise the tree path from $C_x$ to a cell of this subtree
containing $x$ would cross the attachment of $C$ at $x$.
Follow the folded radial segment backwards from $E(x)$ to an
interior point of $B$ on that path. Such a point exists since
$B$ is a strict ancestor of $C_x$. Its hinges have been opening
in precisely the order of Lemma~\ref{path}. Any terminal crossings
of zero length occur at hinges fixing $x$ and can be omitted.
The lemma keeps $\Phi_t(x)$ off the supporting hyperplane of $B$
until the path has flattened into it. During this step that can
happen only for $B=A$ at the end. Then the branches in the parent
hyperplane have exactly their relative positions in the flat
development. This argument includes $x\in\partial U$.

Together with~\eqref{original} this proves injectivity on $U$ and
separation from $\Phi_t(\partial U)$. Compactness of $\clU$ now
makes $\Phi_t|_U$ an embedding. It preserves lengths locally in
cell interiors and across uncut ridges, since their angles stay
positive. Faces of dimension at most $d-3$ lie in $\Cut$.
Curves in the image of $U$ lift continuously, with length preserved
in both directions. Thus the intrinsic distances agree.
\end{proof}

\bigskip
\section{The geometry of the counterexample}\label{geom}

We prove Theorem~\ref{main} by contradiction. We first describe a
limiting arrangement of nine rigid regions and derive necessary
conditions on a motion approaching this arrangement. In~\sref{real}
we realize it by thin convex polytopes and prove simplicity of the
nets. This separates the argument about angles from the construction
of the individual facets.

The limiting surface consists of two copies of a rhombus with a
common boundary, the \defn{rim}. We use the projection onto the
rhombus to label points of both sheets. These labels are called
\defn{material coordinates} and remain fixed during a motion.
The upper surface is partitioned into four polygonal disks $U_i$.
The lower surface is partitioned into one central disk $B$ and
four disks $L_i$. Each disk will consist of actual facets with
the sum of $\pi-\alpha_e$ over hinges within the disk tending to zero. The
eight hinges between disks form four paths, indexed by
$i=0,1,2,3$,
\[
                   B\ \xrightarrow{\ p_i\ }\ U_i
                    \ \xrightarrow{\ q_i\ }\ L_i .
\]
These are the hinges in $J$. Here $p_i,q_i$ are their
current dihedral angles. Their initial values tend to zero, their
final values equal $\pi$, and we allow any limiting values in
$[0,2\pi]$ in between. The four branches are paired at the two
acute corners.

Here is the idea of the proof. Suppose that along a sequence of
bloomings all the other hinges stay uniformly close to flat, with
the maximum deviation tending to zero. Take a small angle $\delta>0$.
Consider the first time both $p$ angles
of one pair are simultaneously at least $\delta$. Write $i$ for the branch just
reaching $\delta$, $j$ for its partner and $k$ for a branch of the
other pair still at or below $\delta$. In the limit the construction forces
\begin{enumerate}
\item $p_j$ to be at least $\pi/2-O(\delta)$, while $p_k\le\delta^2$,
\item $q_i$ to be at least $\pi/2-O(\delta)$, because $L_i$ started
below $U_k$,
\item an intersection of $U_i\cup L_i$ with $U_j$, or an
impossible change of order of $L_i$ and $U_j$.
\end{enumerate}
Only configurations at selected times are passed to the limit.
No bound on the total variation of the angles is needed.

\smallskip
\subsection{The rhombus and the tree}\label{rhombus}

Let $Q$ be the rhombus of side one with acute angle
$\theta=65^\circ$. Write $c=\cos\theta$, $s=\sin\theta$.
Label the sides cyclically $0,1,2,3$, with pairs $\{0,3\}$ and
$\{1,2\}$ at the acute corners. The partner of $i$ is $j=3-i$.
Coordinates along any side are measured from its acute corner.

For each $i$ the hinge $e_i$ between $B$ and $U_i$ is on side $i$,
while the hinge $f_i$ between $U_i$ and $L_i$ is on side $j$.
Put $a=1/10$. In each pair, designate one index $i$ and write $j$
for the other. Place marks for the hinges on short open intervals
centered as follows.
\[
\begin{array}{c|cc}
  &\text{first mark from the corner}&\text{second mark}\\ \hline
 \text{side }i & e_i\text{ at }a/2 & f_j\text{ at }a\\
 \text{side }j & f_i\text{ at }a & e_j\text{ at }2a
\end{array}
\]
Take the half-lengths less than $.005a$. See Figure~\ref{tiles}. The order
along the rim
through this corner is $f_j,e_i,f_i,e_j$. Thus the two marks of
$U_i$ are nested between the two marks of $U_j$.
For example, the designated indices in Figure~\ref{tiles} are $0$
and $2$. In all geometric tests below either member of a pair can
play the role of~$i$.

\smallskip
\noindent\emph{The development.}
Let $S_i$ denote reflection across the line of side $i$. With $B$
fixed, the developed regions lie in the nine tiles
\[
                  Q,\qquad S_i Q,\qquad S_i S_j Q
                      \quad(0\le i\le3,\ j=3-i).
\]
These tiles have disjoint interiors. At an acute corner the five
tiles incident there occupy consecutive sectors of width $\theta$,
since $5\theta<360^\circ$. The two outermost tiles lie strictly on
the same side of the perpendicular bisector of the long diagonal
as this acute corner.
Indeed their directions make angles at least $3\theta/2>90^\circ$
with that diagonal. For either singly reflected tile only the
obtuse corner on the reflecting axis is on the bisector. To see
this, write $A,D$ for the two unit edge vectors at the acute corner.
The bisector has equation $(A+D)\cdot x=1+c$. Reflection in $A$
takes $D$ to a vector with scalar product $c+\cos(2\theta)<0$
with $A+D$. The same holds on interchanging $A,D$.
This separates the two clusters of four tiles. Nonadjacent tiles
can therefore meet only at vertices. Trim all four vertices of
$Q$ by sufficiently small straight cuts after the finitely many
regions needed below have been specified. The nonadjacent tiles
of the trimmed polygon are then strictly separated.

\begin{figure}[htbp]
\centering
\definecolor{ulblue}{RGB}{18,93,143}
\definecolor{llred}{RGB}{170,67,21}
\begin{tikzpicture}[font=\small]
\begin{scope}[scale=1.77]
\draw[draw=black!75,fill=black!7] (0,0) -- (-32.5:1) -- (1.686783,0) -- (32.5:1) -- cycle;
\node at (.84339,0) {$B$};
\foreach \xx/\ang/\idA/\idB in {0/0/0/3,1.686783/180/2/1}{
\begin{scope}[shift={(\xx,0)},rotate=\ang]
\foreach \flip/\id/\pos in {1/\idB/.2,-1/\idA/.05}{
\begin{scope}[yscale=\flip]
\draw[draw=black!75,fill=ulblue!11] (0,0) -- (32.5:1) -- (65:1.686783) -- (97.5:1) -- cycle;
\draw[draw=black!75,fill=llred!10] (0,0) -- (97.5:1) -- (130:1.686783) -- (162.5:1) -- cycle;
\node at (65:.84339) {$U_{\id}$};
\node at (130:.84339) {$L_{\id}$};
\draw[ulblue,line width=2.2pt,line cap=round] (32.5:{\pos-.017}) -- (32.5:{\pos+.017});
\draw[llred,line width=2.2pt,line cap=round] (97.5:.083) -- (97.5:.117);
\end{scope}}
\end{scope}}
\end{scope}
\begin{scope}[shift={(6.35,0)},scale=18,rotate=-32.5]
\draw[fill=black!4,draw=none] (65:.26) -- (0,0) -- (.26,0) -- cycle;
\draw[thick] (65:.26) -- (0,0) -- (.26,0);
\draw[black!50] (0:.033) arc (0:65:.033);
\node[font=\scriptsize] at (32.5:.058) {$65^\circ$};
\draw[ulblue,line width=2.6pt] (.045,0) -- (.055,0);
\draw[llred,line width=2.6pt] (.095,0) -- (.105,0);
\draw[llred,line width=2.6pt] (65:.095) -- (65:.105);
\draw[ulblue,line width=2.6pt] (65:.195) -- (65:.205);
\node[ulblue,below left] at (0:.05) {$e_i$};
\node[llred,below left] at (0:.10) {$f_j$};
\node[llred,above left] at (65:.10) {$f_i$};
\node[ulblue,above left] at (65:.20) {$e_j$};
\node[right] at (65:.26) {side $j$};
\node[right] at (0:.26) {side $i$};
\end{scope}
\end{tikzpicture}
\caption{Left, the nine containing tiles before trimming.
Only a subset of each tile is used. Right, the order of the marks
near an acute corner, enlarged. Blue marks join $B$ to the upper
regions and red marks join them to the lower regions. The marks
are exaggerated in length.}\label{tiles}
\end{figure}

\smallskip
\subsection{How intersections will be tested}\label{testing}

Until \sref{sec:slits} we work with the limiting planar regions.
Whenever we prescribe an open patch in a region we reserve a
slightly larger closed polygonal patch there. At the rim
this is understood in the relative topology. Regions will be drawn
after all the requirements have been given.

The construction in \sref{sec:slits} gives a sequence of convex
polytopes with the following properties.
\begin{itemize}[nosep]
\item Each region consists of nearly coplanar facets joined in a tree.
If the internal hinges stay within $o(1)$ of flat, its position converges to
the rigid placement
given by the eight indicated rotations. We fix a facet in $B$ so the central
region is stationary in the limit.
\item Within a region the cuts are disjoint \defn{slits} from the
boundary to interior vertices. In projection these slits lie on a fixed
finite family of lines, independent of
the sequence index. They are parallel to a common direction $D_0$ chosen
generically near the short diagonal of $Q$. None of their lines
passes through a corner of the original rhombus. The retained
part of each marked hinge tends to a nontrivial segment inside its mark.
\end{itemize}

Suppose a subsequence admits bloomings on which the maximum
deviation of any internal hinge from flatness tends uniformly to zero.
There are boundedly many hinges. Each internal angle then changes
by $o(1)$ from its initial value. The other eight initial angles
tend to zero, so using their actual dihedral angles in place of their
increases introduces only $o(1)$ error. The placements and their
linear parts converge as in Lemma~\ref{lem:realize}.

The eight angle functions need not have a convergent subsequence.
We take limits of configurations at individually chosen times,
which can depend on the sequence index. By an \defn{ideal placement}
we mean the one given by the eight rotations alone, with angles in
$[0,2\pi]$. The errors tend to zero uniformly in these angles.

\smallskip
\noindent\emph{Transverse intersections.}
Suppose two ideal patches intersect transversely along an open
segment in their interiors. If neither material preimage is contained
in a slit line, choose a point avoiding the finitely many slits on
both patches. Near the two preimages the actual surfaces are graphs
over smaller disks in the limiting planes. Indeed, after identifying
each limiting plane with its material coordinates, the projected
map on a fixed uncut disk is $f(u)=u+g(u)$, where both $\|g\|_\infty$
and the Lipschitz constant of $g$ are $o(1)$. The latter bound
follows by integrating the linear parts along segments. Thus $f$
is injective and covers a smaller disk, by applying the contraction
mapping theorem to $u\mapsto z-g(u)$ for each $z$ in that disk.
A short path on the first patch crossing the second plane still
has endpoints on opposite sides of the second graph. By continuity
this gives coincident interior points in the actual motion.
The same reasoning applies to a crossing at a retained
hinge if points just to either side of the hinge lie on opposite
sides of the second plane. In this case take a short path across
the interior of the retained edge and use its two endpoints for
the sign test. The path can be chosen in the two incident facets
near a point of the limiting segment away from all crease lines
other than the rim.

In particular, suppose the two preimage lines pass through the
same corner of the original rhombus. Neither can be a slit line.
We call such preimages radial. The actual test segments can
be far from the corner.

\smallskip
\noindent\emph{Changes of order.}
We use the following sign argument. On a compact parameter
range let $H$ be a continuous ideal comparison. Suppose every
limiting zero is excluded by transverse intersection except on a
compact exceptional set. Near that set suppose the actual surfaces
allow a continuous signed comparison $H_n=H+o(1)$ which never
vanishes on the motions. Then for all small fixed $d>0$, all
configurations on the motions with $|H|\le d$ lie in this neighborhood
for all sufficiently large $n$. Otherwise compactness gives an
excluded limiting zero outside it. Therefore on an interval confined
to the parameter range a path cannot go from $H\ge d$ to $H\le-d$
or vice versa. On the portion between the last visit to one level
and the first to the other, $H_n$ would change sign. In particular
when the path starts with $H\ge d$ and ends with a limit in the
exceptional set, the actual comparison at the end is positive.
The same argument starting at a known strict actual order prevents
an opposite strict limiting order.

For graph comparisons at a prescribed material point we use
the same projection argument. Near each exceptional configuration
project onto a fixed plane, or onto the plane moving with one of
the ideal patches. A uniform slit-free neighborhood of the points on both
sheets suffices, by compactness. The comparison is continuous also
for varying points. Indeed the projected map on a small material disk
is the identity plus a map with small Lipschitz constant, after a
rigid change of coordinates. The local inverses therefore vary
continuously and agree on overlaps close to the prescribed points.

\smallskip
\subsection{Forcing different opening times}\label{separate}
We now specify the first set of patches. Choose $\delta>0$ sufficiently
small. All angular estimates below are uniform as $\delta\downarrow0$.
We first fix $\delta$ and the patches, and only then let the sequence
index tend to infinity. Angles are in radians unless indicated otherwise.
Write
\[
 r_* = \arctan\frac{\sin\delta}{c(1-\cos\delta)},\qquad
 b_* = r_*-\delta^4.
\]

\smallskip
\begin{lemma}\label{timing}
Finitely many pairwise disjoint patches in the upper sheet force
the following conclusions for every limit of configurations with
$p_i=\delta$.
\begin{enumerate}
\item For the partner $j$ of $i$, $p_j\notin[\delta^2,b_*]$.
\item For either index $k$ of the other pair,
$p_k\notin[\delta^2,\delta]$.
\end{enumerate}
\end{lemma}
\smallskip
\begin{proof}
First consider two incident sides making angle $\phi=65^\circ$ or
$115^\circ$. Use their common vertex as origin. Take the axis of
the second sheet along the positive horizontal $x$-axis, with the
rhombus above it in the $(x,y)$-plane. The first axis has direction
$(\cos\phi,\sin\phi)$. Both upper sheets rotate upwards, the first
by $\delta$, the second by $r$ in the interval of the corresponding assertion.

Write $(X,Y,Z)$ for the resulting coordinates in space. The second
plane has equation $H=Z\cos r-Y\sin r=0$. At the rotated unit vector
of the $x$-axis on the first sheet we have
\[
 H=\sin\phi\bigl(\sin\delta\cos r-
             \cos\phi(1-\cos\delta)\sin r\bigr)>0 .
\]
This uses $r<r_*$ at an acute corner. At the unit vector of the first
axis, $H=-\sin\phi\sin r<0$. Thus the intersection ray is strictly
inside the first sector and has $Z>0$. In the second sheet its
material distance from the second axis is $Z/\sin r>0$. Its signed
material distance from the first axis is
\[
  X\sin\phi-\cos\phi\,Z/\sin r
    =Z\bigl(\cot\delta-\cos\phi\tan(r/2)\bigr)>0 ,
\]
since $X\sin\phi-Y\cos\phi=Z\cot\delta$. Thus the ray is also
strictly inside the second sector. Its two material preimages are
different rays. A point off both axes moves in horizontal projection
by a nonzero vector perpendicular to its own axis, so it cannot
reach the same position by these two rotations.

For each $r$ take two small disjoint angular intervals about the
two material directions. They work throughout a neighborhood of $r$.
Take a finite subcover of the compact parameter interval. For each
member use a separate narrow radial band inside a small disk at
this corner, putting the two patches in the corresponding angular
intervals at the same radii. One may take small polygonal disks
containing subsegments of the two rays and shrink the parameter
neighborhoods before taking the subcover. Uniform scaling about the
corner allows all radii to be chosen afterwards. Use different bands
for the two orders of a pair. The transverse test now excludes every
indicated $r$.

For opposite sides the same argument uses lines parallel to the sides.
The material distances to the respective axes at the crossing are
\[
             \frac{s\sin r}{\sin(r+\delta)},\qquad
             \frac{s\sin\delta}{\sin(r+\delta)}.
\]
Each lies strictly between zero and $s$, and their sum exceeds $s$.
The two preimage lines are therefore distinct. Use one fixed longitudinal
coordinate per unordered parallel pair for both orders, measured
along one of the sides from its acute corner.
Every longitudinal coordinate in $(.65,.75)$ gives an interior point
on both lines, since $c<.65<.75<1$. Again take a finite cover and
use separate narrow longitudinal bands for its members.

To avoid conflicts between the two different parallel pairs, first
fix the reference longitudinal value $(1+c)/2$ for the first
pair. For each parameter of the second pair choose a longitudinal
value avoiding the first reference line at both material points.
Only two values are excluded. Keep positive clearance on a finite
subcover, then split the bands for all cover members of both orders of each
family within that clearance.
In these tests the material lines are parallel to the sides and
hence transverse to the slits. Finally the corner disks
can be taken arbitrarily small, disjoint from this finite construction.
\end{proof}

\smallskip
\subsection{Selecting a configuration}\label{selected}

For all sufficiently late members the initial marked angles are below
$\delta$. In each motion let $\tau_1$ be the first time both $p$ angles of
some pair are simultaneously at least $\delta$. Call this pair $i,j$, with
$p_i(\tau_1)=\delta$. At least one index $k$ of the other pair
has $p_k(\tau_1)\le\delta$ by continuity. Pass to a subsequence fixing
these indices and taking a limit at $\tau_1$. We suppress the sequence
index, using the same
letters for angles on a motion and their values in a specified
limit. Write $p=p_i$, $q=q_i$,
$r=p_j$ and $v=p_k$. In this limit Lemma~\ref{timing} gives
\begin{equation}\label{timingvalues}
             p=\delta,\qquad r>b_*,\qquad v<\delta^2.
\end{equation}
An angle small at this time could have been much larger earlier.
Our comparisons will be on carefully selected intervals ending
at $\tau_1$, with the left endpoint determined separately in each
motion.

Use the acute corner of $i,j$ as origin and side $j$ as positive
$x$-axis. The inward distances from sides $i,j$ in these coordinates
are $sx-cy$ and $y$, respectively. The two other sides $k_1,k_2$ have inward
distances $s-(sx-cy)$ and $s-y$, respectively. We take the positive vertical
direction towards the upper sheet.

In the frame of $U_i$, opening $f_i$ first carries a point $(x,y)$
of $L_i$ to $(x,y\cos q,-y\sin q)$. Rotate this frame upwards
about side $i$ by $p$. Put $C=\cos p$, $S=\sin p$. Direct rotation
gives the following position of the lower point.
\begin{align}
 d&=sx-cy\cos q,\qquad \Lambda=(1-C)d-Sy\sin q, \notag\\
 X&=x-s\Lambda,\qquad Y=y\cos q+c\Lambda,\qquad Z=S d-Cy\sin q .\label{rotation}
\end{align}
The position of a point of $U_i$ is given by the same formula with
$q=0$. The formula gives the position at any instant, regardless
of the order of the rotations. Indeed the hinge tree determines
relative placements uniquely. The signs follow because opening
an upper sheet from a fixed lower one initially raises it, while
opening a lower sheet from a fixed upper one initially lowers it.

\smallskip
\noindent\emph{The patches.}
Write $m=y/x$ for the slope of a ray from the corner and set
$\mu=1/30$. Let $e$ denote
the center $.05$ or $.2$ of the mark $e_j$. As before $a=.1$.
For each ordered pair $i,j$ reserve the following patches, with
small closed enlargements. We call the portions reaching $m=0$
the \defn{rim collars}.
\begin{align*}
 U_i &: \quad |x-a|<.003,\quad 0\le m<2\delta^3,\\
 L_i &: \quad .038<x<.224,\quad 4\delta^2<m<.08,
       \quad\text{extended down to }m=0\text{ for } |x-a|<.003,\\
 B &: \quad |x-e|<.003,\quad 0\le m<\delta^2,\\
 U_j &: \quad .038<x<.224,\quad 4\delta^3<m<.08,
       \quad\text{extended down to }m=0\text{ for } |x-e|<.003.
\end{align*}
For $k$ opposite $i$ or $j$ take $u=.25$ or $.32$, respectively,
and reserve in addition
\[
\begin{array}{c|cc}
 & |x-u| & m \\ \hline
 L_i & <.002 & (\delta^2,2\mu) \\
 U_k & <.01 & (\delta^4,3\mu).
\end{array}
\]

\bigskip
\section{The angular obstruction}\label{obstruction}

\subsection{Rotations and comparison points}\label{critical}
We compare $L_i$ with $U_j$ in the frame of $U_j$. When their
planes coincide in the limit, we will have to compare the order
of the actual surfaces at two different points. For this we reserve
paths joining the points along which both surfaces remain uncut.

Write $C=\cos p$, $S=\sin p$, for $0\le p\le\delta$, and set
\[
 \rho=\arctan\frac{S}{c(1-C)},\qquad
 D=1-s^2(1-C)=\cos\alpha,\qquad
 A=s\sqrt{S^2+c^2(1-C)^2}=\sin\alpha ,
\]
where $\rho(0)=\pi/2$ by continuity and $\alpha=\alpha(p)\ge0$
is small.
In particular $\rho(\delta)=r_*$. For the rest of the angular argument we
use $t$ for an angle, writing
\[
                  t=q-\rho,\qquad w=r-\rho .
\]
In the frame rotating with $U_j$, use
$b=Y\cos r+Z\sin r$, $h=Z\cos r-Y\sin r$.
Equation~\eqref{rotation} gives
\begin{align}
 X&=Dx+A y\cos t, & b_0&=Ax-Dy\cos t,& h_0&=y\sin t,\notag\\
 b&=b_0\cos w+h_0\sin w, & h&=-b_0\sin w+h_0\cos w .
 \label{eq:exactrim}
\end{align}
Here $(X,b_0,h_0)$ uses the frame at $r=\rho$.
One can also verify these equations by noting that at $q=r=\rho$
the two planes coincide and the map from $L_i$ to $U_j$ is
the reflection
\[
 M(x,y)=(Dx+Ay,Ax-Dy).
\]
At $(t,w)=(0,\pi)$ and $(\pi,0)$ the two planes again coincide,
and the maps are respectively $R_{-\alpha}$ and $R_{\alpha}$,
where $R_\beta$ denotes counterclockwise planar rotation by $\beta$.

\smallskip
\noindent\emph{The cuts to be avoided.}
A \defn{protected chain} is a path along which we require a
small relative neighborhood to remain uncut. We need one such path in each $L_i$ and
in each $U_j$.
Each chain consists of straight segments and short circular arcs
on which transverse projection onto $D_0^\perp$ is strictly
monotone along the entire chain. The chain lies in the interior
of its region except at points in the relative interiors of
retained hinges. The finite arrangement of lines and rays in~\sref{sec:slits} will
determine the limiting hinges. Choose the paths after fixing this
arrangement, avoiding its vertices.
By strict monotonicity each line used for the internal cuts meets
the chain at most once.

Let $F=(x_f,0)$ and $E=(x_e,0)$ be points inside the limiting
hinges $f_i$ and $e_j$, chosen after the arrangement is fixed.
In the construction of these paths, $A,D,M,\alpha$ take their
values at $p=\delta$. Protect the segments
\[
          [F,ME]\text{ in }L_i,\qquad [MF,E]\text{ in }U_j .
\]
They correspond under $M$. Their interiors are in the stated
patches. For example away from the rim collars the height on
each segment is bounded below by a positive constant times $\delta$.
This follows by linear interpolation since $A\sim s\delta$.

Choose two comparison points $P_f,P_e$ with $m$ close to $\mu$
and $x$ near the following values.
\[
 \begin{array}{c|cc}
 e & x(P_f)&x(P_e) \\ \hline
 .2&.080&.214\\
 .05&.114&.042
 \end{array}
\]
In the first row regard the points as fixed in $L_i$. Extend the
protected chain in $L_i$ to
\[
                P_f,\ F,\ ME,\ P_e
\]
by straight segments. In $U_j$ extend the chain to
\[
          R_\alpha P_f,\ MF,\ E,\ R_{-\alpha} P_e ,
\]
and append at the two ends the two arcs
$R_\beta P_f,R_\beta P_e$ for $-\alpha\le\beta\le\alpha$.
In the second row regard the points as fixed in $U_j$. The
extended straight chains in $U_j,L_i$, respectively, are
\[
       P_e,\ E,\ MF,\ P_f
       \qquad\text{and}\qquad
       R_\alpha P_e,\ ME,\ F,\ R_{-\alpha}P_f .
\]
Append the two arcs to the latter chain.
In both cases the extra straight segments correspond under
$R_{-\alpha}$ at the $e$ end and under $R_\alpha$ at the $f$ end,
mapping $L_i$ to $U_j$.

\begin{figure}[htbp]
\centering
\definecolor{sea}{RGB}{26,88,128}
\definecolor{carm}{RGB}{169,63,14}
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\begin{scope}[shift={(0,3.6)}]
\node[anchor=east] at (-.24,1) {$L_i$};
\draw[black!65] (-.25,0) -- (13,0);
\draw[black!80,line width=1.5pt] (2,0)--(2.4,0);
\draw[black!80,line width=1.5pt] (10,0)--(10.4,0);
\draw[line width=1.3pt,carm] (.35,1.5) -- (2.2,0);
\draw[line width=1.3pt,sea] (2.2,0) -- (10.14,.67);
\draw[line width=1.3pt,carm] (10.14,.67) -- (12.2,2);
\foreach \x/\y in {.35/1.5,2.2/0,10.14/.67,12.2/2}{\fill (\x,\y) circle (1.5pt);}
\node[above] at (.35,1.5) {$P_f$};
\node[below] at (2.2,0) {$F$};
\node[above left] at (10.14,.67) {$ME$};
\node[above] at (12.2,2) {$P_e$};
\node[below,black!60] at (10.2,0) {$e_j$};
\end{scope}
\node[anchor=east] at (-.24,1) {$U_j$};
\draw[black!65] (-.25,0) -- (13,0);
\draw[black!80,line width=1.5pt] (2,0)--(2.4,0);
\draw[black!80,line width=1.5pt] (10,0)--(10.4,0);
\draw[line width=1.3pt,black!60] (.4,1.1) to[bend left=5] (.3,1.9);
\draw[line width=1.3pt,black!60] (12.25,1.3) to[bend right=5] (12.15,2.7);
\draw[line width=1.3pt,carm] (.3,1.9) -- (2.16,.36);
\draw[line width=1.3pt,sea] (2.16,.36) -- (10.2,0);
\draw[line width=1.3pt,carm] (10.2,0) -- (12.25,1.3);
\foreach \x/\y in {.3/1.9,2.16/.36,10.2/0,12.25/1.3}{\fill (\x,\y) circle (1.5pt);}
\node[above] at (.3,1.9) {$R_\alpha P_f$};
\node[below,black!60] at (2.2,0) {$f_i$};
\node[above right] at (2.16,.36) {$MF$};
\node[below] at (10.2,0) {$E$};
\node[below right] at (12.22,1.35) {$R_{-\alpha}P_e$};
\end{tikzpicture}
\caption{The two chains for $e=.2$, drawn schematically
in separate material coordinates. Only $F$ on $L_i$ and $E$ on $U_j$
are hinge points of the respective chains. The central segments in
blue correspond under $M$. The two end segments in red correspond
under the two rotations. The gray arcs allow the comparison points
to vary as $p$ varies.}\label{chains}
\end{figure}

\smallskip
We check the chains for both rows of the table, see
Figure~\ref{chains} for the first row. In the $L_i$ and
$U_j$ coordinates the allowed slopes $m$ reach zero at the
respective hinge collars. Outside them each segment has slope
$m$ bounded below by a positive constant times $\delta$, by
linear interpolation. The shorter arcs stay near slope $\mu$. The endpoint
coordinates in the table give strictly increasing
values of $x+\tan(\theta/2)y$, the projection along the long diagonal
up to a constant factor, in the indicated orders. On each arc the projection increases
with $\beta$ because its derivative is $x\tan(\theta/2)-y>0$. These properties persist
for $D_0$ close to the short diagonal. Each $L_i$ and each $U_j$
receives just one protected chain. The points may be chosen to
avoid every arrangement vertex on the chains. Indeed the hinge
points vary in open segments on distinct lines after applying $M$,
and the two comparison points vary in open disks. Incidence of a
fixed vertex with a joining segment is a proper collinearity
condition, and for an arc it suffices to avoid its radius.
The rule in~\sref{sec:slits} will therefore give the chains positive
clearance from all slits.

\smallskip
\subsection{Two angular inequalities}\label{ang}
Consider the limiting angles at the time $\tau_1$ in~\eqref{timingvalues}.
We first show that $r\ge r_*$. If $b_*<r<r_*$ then
$h/x=-A\sin w>0$ of order $O(\delta^5)$ at $y=0$.
On $U_i$ set $q=0$. The coefficient of $y$ in $h$ is $-1+o(1)$.
At the resulting positive root $m=O(\delta^5)$ and $b/x\sim s\delta$.
Varying $x$ near $a$ gives a transverse segment in the prescribed
patches of $U_i$ and $U_j$, with radial preimages. This is impossible.

Use the maximal closed interval ending at $\tau_1$ on which
$p\le\delta$. If it starts after time zero, then initially on this
interval $p=\delta$ and $r<\delta$, by the first-time condition.
It has positive length since $r>\delta$ just before $\tau_1$.

It remains to control $q$ and $r$ when either hinge can turn past
flatness. We track one lifted angle between two rays and use both
ends of the interval $[0,2\pi]$.

Take $P=P_e$ or $P_f$ from~\sref{critical}. If $e=.2$, use $P$
itself as a material point $(x,y)$ of $L_i$. If $e=.05$, use
$R_{\alpha(p)\cos t}P$ on $L_i$, so that at the two rotational
coincidences of the planes its image on $U_j$ is $P$. In either case
we can choose the initial points and $\delta$ so that
$.99\mu<m=y/x<1.01\mu$ throughout.

Let $\psi$ be the continuous argument of $Y+\mathrm iZ$ near $-q$.
By~\eqref{rotation}, uniformly for these slopes,
\begin{equation}\label{eq:rimpsi}
     \psi=-q+p\big((s/m)\cos q-c\big)+O(p^2).
\end{equation}
Set $H=2\pi+\psi-r$. For the current $p,m$ define the continuous
argument
\[
    \phi(t)=\arg\big(A-Dm\cos t+\mathrm i m\sin t\big),
                 \qquad \phi(0)=\pi .
\]
We have $Dm>A$. For fixed $p,m$ the numerator of the derivative
of this argument is $Am\cos t-Dm^2<0$, so $\phi$ decreases strictly
and $\phi(\pi)=0$. By~\eqref{eq:exactrim},
\begin{equation}\label{eq:rimphi}
                         H=\phi(t)-w .
\end{equation}
Indeed the arguments agree modulo $2\pi$ and at $p=0$ both sides
are $2\pi-q-r$. We use the decrease of $\phi$ only with the
parameters fixed at a single configuration.

\smallskip
\noindent\emph{The two levels.}
At $H=0$ or $2\pi$ the point of $L_i$ lies in the plane of $U_j$
at material coordinates $(X,\sqrt{Y^2+Z^2})=(x,y)+O(\delta)$,
inside its patch. Distinct planes give a transverse intersection
with radial preimages. To identify coincidences of the planes, consider three cases.
\begin{enumerate}
\item At $p=0$ the planes coincide at these levels for
$q+r=2\pi$ and $q+r=0$, respectively. The relative map is the identity.
\item For $p>0$, $H=2\pi$ requires $q,r=O(\delta)$
by~\eqref{eq:rimpsi}. Then the coefficient $-A\sin w$ of $x$ in
$h$ is positive, so the planes are distinct.
\item For $p>0$, coincidence at $H=0$ requires
$\sin w=\sin t=0$ by~\eqref{eq:exactrim}. The ranges of $q,r$
and~\eqref{eq:rimphi} leave only $(t,w)=(0,\pi)$ and $(\pi,0)$.
The relative maps are $R_{-\alpha(p)}$ and $R_{\alpha(p)}$.
\end{enumerate}
At each exception the material points on both sheets lie on the
protected chains, since $\alpha(p)\le\alpha(\delta)$. For either
level $l$, the ideal height is
$h=\sqrt{Y^2+Z^2}\,\sin(H-l)$. Near the exceptions the actual
height above the graph of $U_j$, divided by
\[
             \sqrt{Y^2+Z^2}\,\frac{\sin(H-l)}{H-l}
\]
with the quotient continued at zero, gives a continuous nonzero
comparison $H-l+o(1)$. We can therefore use the sign argument
of~\sref{testing} at both levels.

At $\tau_1$ we have $r\ge r_*$ in the limit, so $H<2\pi$ with
a fixed margin by~\eqref{eq:rimpsi}. Working backwards yields
\begin{equation}\label{eq:rimloworder}
                     \psi-r\le0
\end{equation}
at every limiting configuration on the chosen interval.
At its start $H$ is positive with a fixed margin. This is immediate
at time zero. Otherwise $p=\delta$ and $r\le\delta$ in the limit.
For $q\le2\pi-.1$ use $2\pi-q\ge.1$, and for larger $q$ use
$(s/m)\cos q-c>2$ in~\eqref{eq:rimpsi}. Working forwards gives,
at $\tau_1$ in the limit,
\begin{equation}\label{eq:rimhighorder}
                          w\le\phi(t).
\end{equation}
At equality the actual height of $L_i$ above $U_j$ at this comparison
is strictly positive for all sufficiently late members. We will
need this strict order at both rotational coincidences.

\smallskip
\subsection{A lower bound on the second angle}\label{lower}
We will show that $q\ge r_*$ at our limiting configuration.
The proof has two steps. If $q$ is small, a point that was below
$U_k$ would have to move above it. To make this precise we go
back to the last time one of three angles was at a prescribed
level. For larger $q$ a direct transverse intersection test suffices.

\smallskip
\noindent\emph{Small angles.} Suppose first that the limiting $q$ at $\tau_1$
is less than $.1$. Take the maximal closed interval
$[\tau_0,\tau_1]$ ending there on which
\[
                p\le\delta,\quad v\le\delta,\quad q\le .1 .
\]
It has positive length. Choose $(x,y)$ on $L_i$ with $|x-u|<.001$
and $1.95\mu<m<2\mu$, avoiding slit lines on both sheets at their
initial placement. Throughout this interval the point projects
into the patch of $U_k$ since $(X,Y)=(x,y\cos q)+O(\delta)$
and the inverse projection of $U_k$ changes horizontal coordinates
by $O(1-\cos v)=O(\delta^2)$. The vertical height of a point above
the plane of $U_k$ is
\[
                    G=Z-\tan v\,D_k(X,Y),
\]
where $D_k$ is the inward distance to side $k$. Indeed the rotation
about $k$ multiplies that distance by $\cos v$ in horizontal
projection and raises the point by the original distance times $\sin v$.
At every zero with $p>0$ we have
\begin{equation}\label{derivs}
                    G_x>0,\qquad G_y<0.
\end{equation}
If $k$ is opposite $i$, use $sX-cY=Cd+Sy\sin q$. We obtain
\[
 G_x=s(S+C\tan v),\quad
 G_y=-c(S+C\tan v)\cos q-(C-S\tan v)\sin q.
\]
If $k$ is opposite $j$, use $D_k=s-Y$. At a zero,
$\tan v=Z/(s-Y)\le S d/(s-Y)\le .35 S$, since $x<.33$, $Y<.023$ and $d\le sx$.
Thus $G_x=s(S+c(1-C)\tan v)>0$ and
\[
 G_y=-cS\cos q-C\sin q+
   \tan v\bigl((1-c^2(1-C))\cos q-c S\sin q\bigr)<0,
\]
using $c>.35$.

The direction $(-G_y,G_x)$ and its horizontal projection lie in the
first quadrant in this small $q$ range. Indeed $X_x,Y_y>0$ and
$X_y,Y_x\ge0$ by~\eqref{rotation}. The inverse projection on
$U_k$ changes directions by $O(\delta^2)$, so both lines avoid
the slits' direction. At $p=0$ the sole zero has $q=v=0$.
At that exception the chosen point is off both sets of slit lines.
The actual vertical difference from the graph of $U_k$ is then a
continuous nonzero comparison $G+o(1)$, as in~\sref{testing}.

Pass to a subsequence on which either $\tau_0=0$ throughout or
$\tau_0>0$ throughout. In the latter case fix which of the three
constraints holds with equality at $\tau_0$ on the actual motions.
We claim that the limiting $G$ there is strictly negative. For $v=\delta$
we have $D_k>.55$ and $Z\le sx\delta<.33\delta$.
For $q=.1$ the negative term $-Cy\sin q$ dominates.
If $p=\delta$ at this left endpoint, the first-time condition gives
$r<\delta$ on each motion, hence $r\le\delta$ in the limit. Now
\eqref{eq:rimloworder} at $P_f$ on the longer interval of~\sref{ang}
gives
\[
 q\ge\delta\big((s/(1.01\mu))\cos(.1)-c-1\big)-O(\delta^2)
             \ge22\delta .
\]
Thus $Z/x\le s\delta-Cm\sin(22\delta)<0$.
If $\tau_0=0$ the actual lower sheet starts strictly below
the upper one. Either way the limiting $G$ at $\tau_1$ cannot
be strictly positive.

Yet at $\tau_1$, keeping this $x$ and first taking $m=2\delta^2$,
we have $G>0$ since $p=\delta$ and $v\le\delta^2$.
The whole segment from this point to our comparison stays in the
two patches under vertical projection. Indeed $Y/x$ has slope at
least $.9$ in $m$ and positive constant term $sc(1-C)$, and undoing
the projection of $U_k$ changes coordinates by $O(\delta^4)$. A zero anywhere
on the segment would pass the transverse test above.
This contradiction excludes $q<.1$.

\smallskip
\noindent\emph{Larger angles.} Now suppose $.1\le q<r_*$ in the limit. We must check
that the intersection stays in the narrow patch of $U_k$.
At $x=u$ the positive root of $Z=0$ is
\[
  y_0=\frac{xsS}{cS\cos q+C\sin q},\qquad
  Y(y_0)=\frac{xsS(\cos q-c\tan(\delta/2)\sin q)}
                         {cS\cos q+C\sin q}.
\]
In particular $y_0/x\asymp\delta$ and
$Y(y_0)\ge c_1\delta(r_*-q)$ with an absolute $c_1>0$.
If $r_*-q\ge\delta^2$, then $Y(y_0)\ge c_1\delta^3$.
Also $Y(0)=xsc(1-C)\asymp\delta^2$. By affinity $Y$ stays
above a positive constant times $\delta^3$ and is $O(\delta)$
on $[0,y_0]$. On $[2x\delta^2,y_0]$ both patches therefore
apply. The inverse projection on $U_k$ changes coordinates by $O(\delta^4)$.
At the left endpoint $G>0$ and at the right $G\le0$.
A zero has $G_x>0$, $G_y<0$ as above. Here $-G_y$ is bounded
below since $q\ge .1$ and $G_x=O(\delta)$. A tangent in $L_i$ is
$(-G_y,G_x)$, of slope $O(\delta)$.
Since $X_x=1+O(\delta^2)$, $Y_x=O(\delta^2)$ and the inverse
projection on $U_k$ changes directions by $O(\delta^4)$, the other material
slope is also $O(\delta)$. Neither is a slit direction.
We have proved
\begin{equation}\label{eq:rimnear}
                        t=q-r_*>-\delta^2 .
\end{equation}

For $-\delta^2<t<0$ use the same root $y_0$ with $x=e$.
Here $0<Y(y_0)/X=O(\delta^3)$, $X=e+O(\delta^2)$ and
$y_0/x\sim s\delta$. The point belongs to the interior of the
$B$ patch at $e_j$ and the $L_i$ patch behind it. The planes
meet transversely since $Z_y<0$, and both preimages are radial.
Thus even this interval is excluded, proving $t\ge0$.

\smallskip
\noindent\emph{What remains at $\tau_1$.}
In the notation of \S\S\ts\ref{critical} and~\ref{ang} we have shown
\[
                 t\ge 0,\qquad w\ge 0,\qquad w\le\phi(t).
\]
The third inequality holds at both comparison points, using the
value of $m$ at the point in question. Since $\phi$ is strictly decreasing, with
$\phi(0)=\pi$ and $\phi(\pi)=0$, the three possible coincidences
of the two planes are precisely the three marked points of
Figure~\ref{anglesfig}. All other cases will give a transverse intersection.
At the marked points it is the order of the surfaces in the
approximating polytope that gives the contradiction.

\begin{figure}[htbp]
\centering
\definecolor{shadeblue}{RGB}{26,88,128}
\begin{tikzpicture}[font=\small, x=1.78cm,y=1.33cm]
\pgfmathsetmacro{\aa}{sin(65)*sqrt(sin(.5)^2+cos(65)^2*(1-cos(.5))^2)}
\pgfmathsetmacro{\ddm}{1-sin(65)^2*(1-cos(.5))}
\fill[shadeblue!15] (0,0)--(0,pi)
 -- plot[domain=0:3.14158,samples=90,variable=\v]
 ({\v},{rad(atan2(max(0,sin(deg(\v))),30*\aa-\ddm*cos(deg(\v))))})
 --(pi,0)--cycle;
\draw[->] (-.08,0)--(3.65,0) node[right] {$t$};
\draw[->] (0,-.12)--(0,3.68) node[above] {$w$};
\draw[thick,shadeblue] plot[domain=0:3.14158,samples=90,variable=\v]
 ({\v},{rad(atan2(max(0,sin(deg(\v))),30*\aa-\ddm*cos(deg(\v))))});
\foreach \x/\y in {0/0,0/3.14159,3.14159/0}{\fill (\x,\y) circle[radius=2pt];}
\node[below left] at (0,0) {$(0,0)$};
\node[left] at (0,pi) {$(0,\pi)$};
\node[below] at (pi,0) {$(\pi,0)$};
\node[shadeblue,above right] at (1.55,1.38) {$w=\phi(t)$};
\end{tikzpicture}
\caption{The angular inequalities, illustrated with
$m=1/30$ and $\delta=0.5^\circ$.}\label{anglesfig}
\end{figure}

\smallskip
\subsection{The final obstruction}\label{partner}
At the limiting configuration selected in \sref{selected}, $w=r-r_*\ge0$.
Together with $t\ge0$, the decreasing argument in
\eqref{eq:rimhighorder} gives
\[
                    0\le t\le\pi,\qquad 0\le w\le\pi.
\]
At $t=\pi$ we must have $w=0$, and at $w=\pi$ we must have
$t=0$.

Suppose $0<t,w<\pi$. At $y=0$ the height $h$ is strictly
negative. At the slope $m$ of either comparison point it is
nonnegative, by~\eqref{eq:rimhighorder}, since
$0\le\phi(t)-w<\pi$. The linear function $h$ thus has a
transverse zero at a slope $m'\in(0,m]$, where
$b\sin w=y\sin t>0$. Also $X/x=1+O(\delta)$ and $b/x<.05$.
If $b/x>10\delta^3$, choose $x=a$ at that slope. The two
material points are in the $L_i$ and $U_j$ patches at $f_i$.
If $b/x\le10\delta^3$, then
\[
                A-Dm'\cos t=O(\delta^3),\qquad
                         m'\sin t=O(\delta^3)
\]
by~\eqref{eq:exactrim}, so $m'\ge(A-O(\delta^3))/D$.
Thus $\sin t=O(\delta^2)$, $\cos t>0$, and $m'\sim s\delta$.
Choose $x=e$ instead and use the $U_j$ rim collar and the $L_i$
patch behind it. In either case the intersection has radial
preimages and is impossible.

If $w=0$ and $0<t<\pi$, the plane of $U_j$ passes through
the image of the retained hinge $f_i$. The $L_i$ side has
$h=y\sin t>0$, and the $U_i$ side has $h=-y\sin\rho<0$.
The hinge test applies at $F$, whose image $MF$ on $U_j$
is protected. If $t=0$ and $0<w<\pi$, the plane of $L_i$ contains
the retained hinge $e_j$. In the frame at $r=\rho$ the $B$ side
has height $-y\sin\rho<0$ and the $U_j$ side has height
$y\sin w>0$. Apply the hinge test at $E$, whose preimage $ME$
on $L_i$ is protected.

\smallskip
\noindent\emph{Coincident planes.} It remains to check the three
coincident placements. We compare
actual graph heights in the rotating $U_j$ frame, writing
$L_i<U_j$ if the height of $L_i$ is smaller. At a coincident
placement this order cannot change along any of the protected
common segments, with its hinge endpoint or endpoints deleted.
Indeed a compact subsegment of the open segment has a neighborhood
on both sheets where the converging actual surfaces are graphs.
Cover it by finitely many overlapping graph neighborhoods and
use continuity and absence of collisions. A sign at a hinge
endpoint can be read from the adjacent patch on the other side of
that hinge. More explicitly, start a short distance into this
adjacent patch with a strict limiting height difference. Follow a
short material path across the retained hinge to a fixed interior
point of the segment near the hinge. In a small neighborhood of
the endpoint the opposite sheet is a graph over a disk containing
the projection of this path. The sign of the actual difference
cannot change on it. All such paths can be taken in uncut
neighborhoods because the hinge points are in the relative
interiors of retained edges and the corresponding points on the
other sheet are protected.

In the following three cases $p=\delta$ in the limit. Thus
$MF$ and $ME$ have the meanings fixed in \sref{critical}.
At $(t,w)=(0,0)$ the $U_i$ side at $F$ has $h<0$, forcing
$L_i<U_j$ near $MF$. At $E$ the $B$ side has $h<0$, forcing
$U_j<L_i$ near $E$. These orders contradict each other on the
common segment $[MF,E]$.

At $(t,w)=(\pi,0)$ the $U_i$ side at $F$ again forces
$L_i<U_j$. The protected chain from $MF$ to the $f$
comparison transports this order to the comparison point.
But there $\phi(\pi)=w=0$, so the strict actual order following
\eqref{eq:rimhighorder} is $L_i>U_j$.

Finally at $(t,w)=(0,\pi)$ the $B$ side at $E$ has
$h=-y\sin(\rho+\pi)>0$, forcing $U_j>L_i$. The protected
segment from $E$ to the $e$ comparison transports this order to
the comparison point. Here $\phi(0)=w=\pi$, again contradicting
the strict actual order. This exhausts the possibilities.

\bigskip
\section{Realizing the counterexample}\label{real}

\subsection{Drawing the regions}\label{draw}
Here we check that all the patch requirements can be met at once.

\smallskip
\begin{lemma}\label{drawlemma}
On the two copies of the trimmed rhombus there are subdivisions
into polygonal disks with the stated marks and patches.
\end{lemma}
\smallskip
\begin{proof}
All patches in \sref{selected}
are within distance $.34$ of an acute corner. The local patches have radius
less than $.23$. The two remote
tests have disjoint $x$ intervals starting above $.23$. Patches for
the two orders at the same corner occupy disjoint angular sectors,
since $2\arctan(.1)<\theta$.
The opposite-side patches of Lemma~\ref{timing} are farther than
$.34$ from both acute corners by their longitudinal coordinates
(the two corners have coordinates $0$ and $1+c$). Choose the
incident-side patches last in disks of radii less than $.01$ at
the four corners, avoiding all earlier patches. These are finite
collections with positive clearances. We can enlarge the patches
slightly, taking closed polygonal disks as in \sref{testing}.
Trim the corners by amounts small enough to miss all of them and
the marks.

We use the following elementary operation in a polygonal disk.
Start with disjoint small disks each meeting the boundary in one
arc, and finitely many disjoint closed disks in the interior.
Any one of the boundary disks can be joined to any prescribed
interior disk by a thin polygonal strip avoiding the other disks.
Indeed the remaining open set is path connected, so one can first
take a simple polygonal arc. The enlarged disk still meets the
boundary in the same arc. Repeating this operation allows arbitrary
assignments of the interior disks to the boundary disks. At the end
the closure of the remainder is a disk.

On the lower sheet start with the four $L_i$ patches at $f_i$.
Leave the prescribed $B$ collars at $e_j$ free, treating them as
additional boundary disks. Join the assigned interior patches to
the $L_i$ by this operation.
Return the reserved collars to the remainder. This gives a
disk $B$ with all the marks $e_i$.

On the upper sheet, at each acute corner take the designated $i$
of \sref{rhombus}. Start $U_i$ with a thin collar of the rim arc from
just before $e_i$ through the trimmed corner to just beyond $f_i$,
in the order $f_j,e_i,f_i,e_j$. Include the prescribed $U_i$
patch at $f_i$ and the patch of $U_i$ based at $e_i$ behind $f_j$.
Leave free the patch of $U_j$ based at $e_j$ behind $f_i$. Because
all interior patches have positive clearance from the rim and the
prescribed collar patches, the two collars can avoid all remaining
patches, including those at $f_j$. Attach the assigned interior
patches to these two disks.

There remain two labels, one at each acute corner. In the remaining
disk the two marks $f_j,e_j$ at the first corner are joined by a
boundary arc following the new boundary of $U_i$ and avoiding the
two marks at the opposite corner. Take a thin collar of this arc,
including the required patches at $f_j$ and $e_j$, and attach the interior
patches for $U_j$. The final remainder has the other label and
contains all its prescribed patches. All these operations leave the reserved disks
of the other labels untouched. The interfaces may be taken
to reach the rim transversely at distinct points away from the marks
and the corners of the trimmed polygon. On the upper sheet a collar
following the new boundary may end at points of the original rim
on both sides of that boundary arc. Thus on each sheet the interfaces
are disjoint simple arcs between rim points.
Finally, make every interior turn of every interface strictly less
than $\pi/2$ in absolute value. This is achieved by replacing bends
by short polygonal roundings, since the interfaces are disjoint and
the prescribed closed patches have positive clearance. For instance,
in a small disk around the bend, replace it by a tangent circular
arc and subdivide that arc into chords with sufficiently small
angular steps. Every interior angle of a region at an interface bend
is now strictly less than $3\pi/2$.

\end{proof}

\smallskip
\subsection{Realization by a thin convex polytope}\label{sec:slits}
We now give a general construction and then apply it to the two
subdivisions of Lemma~\ref{drawlemma}. Let $Q$ be a convex polygon
without redundant vertices. Give each
of two copies of $Q$ a finite polygonal subdivision into closed
polygonal disks, called regions. Regions may be nonconvex. Suppose
the interfaces on each copy are disjoint simple polygonal arcs
meeting the rim transversely at distinct endpoints in open sides
of $Q$, with each interior turn strictly less than $\pi/2$ in
absolute value. Mark disjoint open intervals, each contained in one open
side of $Q$ and avoiding the interface endpoints of both copies. Each
mark joins two regions, one on each sheet. Suppose the graph of
these joins is a tree. Develop it in the plane by reflecting successive
regions in the supporting lines of their marks.

\smallskip
\begin{lemma}\label{lem:realize}
Suppose every two nonadjacent regions in this development are disjoint,
including their boundaries. Then the double polygon is the limit of
convex $3$-polytopes with simple edge nets. The facets are grouped by
the regions. Within each group the retained hinges form a tree, and
the sum of the angles needed to flatten them tends to zero. Between
groups exactly one rim edge per mark is retained and its initial
angle tends to zero. The number of facets is bounded. Fix a root
facet. If all internal angles stay within $o(1)$ of $\pi$, the
positions of the facets and the linear parts of their maps in
projection coordinates differ by $o(1)$ from those of the rigid
regions, uniformly in the marked angles.
\end{lemma}
\smallskip

\begin{proof}
Translate the origin into the interior of $Q$ and write
$g(x)=\max_j l_j(x)$ for its gauge, where the linear forms $l_j$ define the side
inequalities $l_j(x)\le1$ and
$Q=\{g\le1\}$. Draw the rays of nonlinearity of $g$ from the origin to the vertices
of $Q$ and the complete
supporting lines of all interfaces from \emph{both} subdivisions.
Use each distinct line once. An interface line cannot contain a
side of $Q$, since it meets the interior of $Q$. Choose a direction $D_0$
parallel to none
of these lines, rays or polygon edges, and parallel to no line
between two distinct vertices of this finite arrangement in $Q$,
including its intersections with $\partial Q$. We may require
$D_0$ to lie in any given open interval of directions. We also
exclude directions joining an interior vertex to any of a finite
list of fixed exterior points. In our application these points
are the four corners of the untrimmed rhombus. Write $w$ for transverse projection
on $D_0^\perp$, using a fixed orientation. Choose distinct
projections of points inside all marks, missing the projections
of every existing vertex and every listed exterior point. Take
small closed projection intervals around them, still disjoint and
avoiding all those projections. On either side of each chosen mark
point draw a bracketing line starting at the rim inside its interval.
These lines are nearly parallel to $D_0$ but have nonzero tilts.
As they run inwards from the rim, the left line has strictly
decreasing $w$ and the right line strictly increasing $w$. Their
entire chords can be kept within the selected projection interval by
taking the tilts sufficiently small. Since each bracket is at a
smooth rim point transverse to $D_0$, the chords enter the polygon
in the same choice of direction near $D_0$. Take the brackets close
enough that the rim subsegment between them encounters no old crease.

Add the bracketing lines to the initial arrangement before drawing
the complete lines parallel to $D_0$ through all its interior vertices.
In a bracket's projection interval the new vertices all lie on its
two bracketing lines. They have distinct transverse projections since
these vary strictly and in opposite outward directions along the two
chords. All their interior vertices thus project strictly outside
the rim subsegment between the bracketing lines. No added parallel
line hits this closed subsegment, and no two distinct arrangement
vertices before the addition of the parallels have equal projections.
No line parallel to $D_0$ through an interior vertex hits a listed
exterior point.

For the complete lines drawn, choose affine equations $M_i=0$.
For $\lambda>0$ sufficiently small put
\[
     R(x)=g(x)+\lambda\sum_i |M_i(x)|,\qquad
     Q_\lambda=\{x:R(x)\le1\}.
\]
Every crease inside $Q_\lambda$ is genuine since the strictly
positive slope jumps add. At a transverse crossing of the rim with
a single crease the rim has a genuine corner. In particular this
holds at the ends of the selected segments, which persist as full
edges of $Q_\lambda$ converging to segments strictly inside the marks.
The regions clipped to $Q_\lambda$ retain their incidences for small
$\lambda$ by transversality. Indeed the old interior vertices stay
interior, and near an old interface endpoint the single incident
segment still crosses the rim exactly once. Since $Q_\lambda\subset Q$,
no exterior vertex of the line arrangement enters the interior.

Take the convex polytope
\[
      P_{\lambda,\eta}=\{(x,z): |z|\le\eta(1-R(x))\},
                 \qquad \eta>0 .
\]
Its upper and lower facets project to the cells cut out by the
gauge rays and the complete lines in $Q_\lambda$. Thus the regions on each
sheet are unions of
facets. Every vertex off the rim projects to an interior vertex
of the arrangement and hence belongs in projection to one of the
parallel lines. Cut all interfaces and all rim edges except the
designated edge in each mark.

\smallskip
\noindent\emph{Cuts within a region.}
Make the following choices in the limiting arrangement in $Q$,
before clipping to $Q_\lambda$. Call the vertices present before
adding the parallel lines \defn{old vertices}. In the application we now choose
the chain of~\sref{critical} in each $L_i$ and each $U_j$.
In general we allow at most one such chain in each region. It
must avoid the vertices, be strictly monotone under projection
onto $D_0^\perp$, and lie in the region interior except at retained
hinges. There is no chain in $B$.

Consider a component of a parallel line in the interior of a region.
List its vertices, including the two boundary endpoints. Leave one
gap between consecutive vertices uncut and slit the rest of the
component. If the chain meets this component, leave the unique gap
containing the intersection. Otherwise leave the gap next to an old
boundary vertex, if present, and either end gap if none is present.
There is at most one old vertex on the line.

Each nonempty slit thus runs from a boundary point to an interior
vertex. If a line passes through a reflex corner, two components
can end there. At most one meets the chain, so at most one slit
ends at that corner. No parallel
line meets a selected hinge endpoint. All interior vertices have
been cut and the slits in the region are disjoint, including their
boundary endpoints. Any protected chain stays a positive distance from every
closed slit. Continue its hinge points to the nearby retained edges.
All these choices persist for small $\lambda$, because
the parallel lines meet the rim transversely away from old vertices,
and every crossing with a protected chain has positive clearance
from the vertices of its gap.

Opening a slit from a boundary point to an interior point of a disk
again gives a disk. After all these cuts every vertex is on its
boundary. Hence the number of uncut edges within a region with $m$
facets is $m-1$, by Euler's formula. The adjacency graph across
these edges is connected since the interior of the disk is connected.
Joining the resulting trees along the designated edges gives a tree
on all facets. By planar duality the complementary cut edges form
a spanning tree of the polytope.

\smallskip
\noindent\emph{Separation along a slit.}
Fix $\lambda$ and let $\eta\downarrow0$. The developed group converges
face by face to its projected region. Take coordinates in its plane
with the slit pointing along the positive horizontal axis. Its vertices
in order toward the boundary are $p_0,\ldots,p_r$. Develop the
two copies of the slit, both traversed in that order. On $p_jp_{j+1}$
the direction angle of the left copy minus that of the right copy is
\[
          \sum_{i=0}^{j}\kappa(p_i)>0,
\]
where the \defn{angle defect} $\kappa(p_i)$ is $2\pi$ minus the sum of
the incident face angles at that vertex.
Indeed the gap at the tip $p_0$ equals its defect. At an intermediate
vertex with sector angles $\alpha$ on the left and $\beta$ on the
right, the respective turns are $\pi-\alpha$ and $\beta-\pi$.
Their difference is $2\pi-\alpha-\beta$. These are genuine
vertices of a convex polytope, so
their defects are strictly positive.
Both forward direction angles tend uniformly to zero.

At equal arclength from the tip write $(\Delta x,\Delta y)$ for
the displacement from the right copy to the left copy. On each
pair of corresponding edges, with direction angles $u>v$, its
derivative with respect to arclength is
\[
 2\sin\frac{u-v}{2}
      \left(-\sin\frac{u+v}{2},\cos\frac{u+v}{2}\right).
\]
Consequently $\Delta y>0$ except at the tip and
$|\Delta x|\le o(1)\Delta y$, uniformly along the slit. Both copies
are graphs with slopes $o(1)$. At matched horizontal coordinates
the left copy still lies strictly above the right one, since the
correction to $\Delta y$ is at most $o(1)|\Delta x|$. This proves
separation even arbitrarily close to the common tip.

\smallskip
\noindent\emph{The mouth of a slit.}
Call the boundary end of the slit its \defn{mouth}. In the limit
write $D=(1,0)$, $Y=(0,1)$. The two boundary
rays leaving the mouth on the left and right sides have directions
$B,C$ of arguments $b,c\in(-\pi,\pi)$ respectively. The region
contains the backward ray $-D$ in its interior sector, so $b>c$.
A sufficient condition is
\[
                   b>-\pi/2,\qquad c<\pi/2 .
\]
This holds automatically at a convex or straight mouth, since
$b-c\ge\pi$ there. At an interface bend we have $2\pi-(b-c)<3\pi/2$, hence
$b-c>\pi/2$, implying both inequalities.

To verify the condition, the displacement between the two mouths
from right to left tends in direction to $Y$. A coincidence between
the left outgoing ray and the right slit would give zero as a sum
of a positive multiple of a direction near $Y$ and nonnegative
multiples of directions near $B,D$. These three limiting directions
lie in an open semicircle by $b>-\pi/2$. The analogous test for the
left slit and the right outgoing ray uses $Y,-D,-C$ and $c<\pi/2$.
For the two outgoing rays use $Y,B,-C$. Their arguments
$\pi/2,b,c+\pi$ are in an interval of length strictly less than
$\pi$, since $b>c$, $b-c<2\pi$ and the two strict inequalities
hold. None of the three coincidences is possible.

All remaining pairs of boundary segments are either separated
in the limiting projection or adjacent at an unchanged corner of
nonzero sector angle. This proves simplicity of the developed boundary.
Its winding number counts multiplicity off the edges, since all
facets develop with consistent orientation. By the Jordan curve theorem this
multiplicity is at most one.
There are no interior vertices, so the development is a local isometry
on the interior, including at uncut edges. Two coincident interior
points would give an open set of multiplicity at least two. An
interior point mapping to the boundary would cover points of the
exterior, where the winding number is zero. This proves injectivity
on the entire slit disk.

\smallskip
\noindent\emph{Different regions and convergence.}
Neither endpoint of a retained rim hinge is duplicated by a slit.
For fixed $\lambda$ all other vertices of either incident group lie
strictly to the interior side of that supporting line in projection.
This persists for sufficiently small $\eta$. The two developed
groups therefore lie on opposite sides of their common hinge.
Nonadjacent groups are separated by compactness, taking $\lambda$
small first and then $\eta$ small. This proves simplicity.

For fixed $\lambda$ all slopes on the sheets are $O(\eta)$, so the sum
of all internal openings tends to zero. The angle at a retained rim
edge opens by $\pi-o(1)$. The fixed arrangement bounds the number of facets
independently of
$\lambda,\eta$. With a base facet fixed, the placement
of any facet is a product, along its tree path, of rotations about
the original hinge lines by their opening amounts. Each rotation
about an internal edge tends uniformly to the identity, even for
edges shrinking to a point, since its axis meets a fixed bounded set.
The rim axes converge to the original side lines of $Q$. Continuity
of the products on the compact angle ranges proves the asserted
uniform convergence. On each facet, in the original
projection coordinates, this holds for the linear parts as well,
since the initial graph slopes tend to zero. Here we take
$\lambda\downarrow0$ and $\eta$ sufficiently small for each $\lambda$.
\end{proof}

\smallskip
\subsection{Proof of the main result}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $\delta>0$ sufficiently small for all the preceding strict
estimates. Choose the finitely many patches, the trimming and the
subdivisions of Lemma~\ref{drawlemma}. The tile separation in
\sref{rhombus} gives the separation hypothesis of
Lemma~\ref{lem:realize}. Take $D_0$ sufficiently close to the
short diagonal, with the exclusions of that lemma. Fix all lines
before taking $\lambda_n\downarrow0$ and then $\eta_n>0$ sufficiently
small for each $n$, with $\eta_n\to0$. We obtain convex polytopes with
simple edge nets and precisely the convergence and slit properties
of \sref{testing}.

If~\eqref{escape} failed for every $\varepsilon>0$, we could choose
a subsequence and bloomings with the maximum deviation of all
internal angles from $\pi$ tending uniformly to zero. Then
\sref{testing} would apply. At the first time $\tau_1$ of
\sref{selected}, passing to a limit gives~\eqref{timingvalues}.
\S\S\ts\ref{ang} and~\ref{lower} give the angular inequalities
and \sref{partner} gives a contradiction. This proves the
uniform bound for the polytopes just constructed.

\smallskip
\noindent\emph{Triangular facets and integer coordinates.}
We perturb the whole sequence, so we need no stability assumption
about the existence of a blooming for an individual polytope.

Fix $n$. Perturb the vertices of $P_n=P_{\lambda_n,\eta_n}$ by
arbitrarily small amounts to rational points in general position
and take their convex hull. For small perturbations this triangulates
each old facet. Indeed all old vertices and edges persist by strict
exposure. For an edge, adjust an exposing functional slightly to
keep its values equal on the two endpoints. Every triangle of the
new hull has its three old vertices in a common old facet. Otherwise
a limiting supporting plane along a subsequence gives a contradiction.
No three old vertices are collinear. Thus the limiting triangles
are nondegenerate. They tile the old facets, as is seen by radial
projection of both boundaries from a common interior point. In
particular there are only finitely many possible triangulations.

Keep the same spanning tree of cuts. All new diagonals are uncut,
so these really are additional hinges of the perturbed polytope.
For fixed $n$, the angles needed to flatten them tend to zero
with the size of the perturbation.
The planar development tends to the original simple development
with a triangulation drawn on it. It remains simple for sufficiently
small perturbations. Indeed nonadjacent boundary edges have positive
separation, adjacent ones have distinct outgoing rays, and the
oriented triangles keep their orientations. The same winding number
argument as in Lemma~\ref{lem:realize} applies.

Use the old projected triangles as material coordinates, mapping
each affinely to its perturbed copy. For each hinge use its current
dihedral angle as parameter, including the new diagonals. For a
given triangulation use the same parameters on the corresponding
unperturbed triangles with the added diagonals initially at $\pi$.
For fixed $n$ all maps on the triangles, including their linear
parts, vary continuously with the vertices and these parameters,
after fixing a root triangle. This follows by composing rotations
along the tree. Use the compact cube $[0,2\pi]^{m}$ with $m$
the number of uncut edges. We can take each perturbation smaller than
$\eta_n/n$ and so small
that, uniformly on the cube, the changes in the maps and linear
parts are less than $\eta_n/n$, and the sum of the absolute changes
of the initial angles is less than $1/n$. No uniform lower bound
on triangle angles as $n$ varies is needed.

In these material coordinates the cuts are unchanged. We can therefore
repeat the limiting argument. All limiting
placements and transverse tests in \sref{testing} still apply
if the deviations from flatness away from the eight marked hinges tend uniformly
to zero. This includes every new diagonal. The initial vertical order
on compact interior subpatches is preserved since the original gap
$2\eta_n(1-R(x))$ is bounded below there by a positive constant
times $\eta_n$. Thus such a subsequence of bloomings of the perturbed
nets gives precisely the same contradiction. The number of triangles remains
bounded because the original
number of facets is bounded. Finally dilate each perturbed polytope
by a common denominator of its coordinates. This preserves angles,
simplicity and the existence
of any prescribed angular motion.
\end{proof}

\bigskip
\section{Final remarks}\label{final}

\subsection{The main conjecture}
The question we find most interesting concerns the full range of
motion of the hinges.

\smallskip
\begin{conjecture}\label{conj}
Every nonoverlapping edge unfolding of every convex $3$-polytope
admits a blooming with its original facets rigid.
\end{conjecture}
\smallskip

Here the cuts are prescribed, as in~\sref{model}. We allow the
angles to decrease as well as increase, and to pass through~$\pi$.
Theorem~\ref{main} shows how far one might have to depart from
monotonicity. In the examples there, if a blooming exists, at least
one of the nearly flat hinges must either close substantially or
open substantially past flatness.

Fix a root facet. Let $X\subset(0,2\pi)^{E(T)}$ be the space of
angle vectors giving placements of the cut disk with coincidences
allowed only between boundary points. The conjecture asks whether the
original angle vector
$\alpha$ and the flat vector $\boldsymbol\pi=(\pi,\ldots,\pi)$
always belong to the same path component of~$X$.
We record two further results without proof.

\smallskip
\subsection{Homotopy classes of bloomings}
For every $m\ge1$ there is a convex $3$-polytope with $m+3$ facets,
$2m+2$ vertices and a simple edge net admitting $2^m$ monotone
bloomings which are pairwise nonhomotopic in $X$ relative to the
endpoints. Each opens one hinge at a time, once per hinge.
In fact, writing $F_r$ for the free group of rank~$r$, there is a
split surjection
\[
                   \pi_1(X,\alpha)\longrightarrow F_{2^m-1}.
\]
Both conclusions hold for a simplicial example with $m+4$
vertices and $2m+4$ facets. Thus even when the two configurations
in Conjecture~\ref{conj} are in the same component, that component
can have exponentially large first Betti number.

\smallskip
\subsection{Changing the realization}
Every convex $3$-polytope has a projectively equivalent realization
in which \emph{all} nonoverlapping edge unfoldings bloom monotonically.
For a simplicial polytope one can choose the realization so that
every cut tree admits a monotone motion to its development, with
overlap allowed only at the final instant if the development overlaps.
A single transformation works for all cut trees. As in the affine
unfolding problem~\cite{Bar26,Gho14}, changing the realization can
change the set of trees which give nets.
Thus the assertion concerns the new realization and leaves
Conjecture~\ref{conj} open for the original one.


\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer,
this paper is fully written by ChatGPT-6.3 Astra Pro in response to 
several well chosen prompts.  
The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.
}

\end{document}